\documentclass[11pt,a4paper]{article}
\usepackage[margin=2.4cm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={The Bracken–Melloy Operator: Essential Spectrum, Existence and Simplicity},
  pdfauthor={Niklas Fraccaro},
  pdfsubject={Spectral theory of the Bracken–Melloy operator}
}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Hspace}{\mathcal{H}}
\newcommand{\ess}{\mathrm{ess}}
\newcommand{\BM}{\mathrm{BM}}
\newcommand{\pv}{\operatorname{pv}}
\newcommand{\sinc}{\operatorname{sinc}}
\newcommand{\Log}{\operatorname{Log}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\title{\textbf{The Bracken--Melloy Operator}\\[0.25em]
\large Essential Spectrum, Existence and Simplicity}
\author{Niklas Fraccaro}
\date{}
\makeatletter
\renewcommand{\@maketitle}{%
  \newpage\null\vskip 2em%
  \begin{center}%
    \let\footnote\thanks
    {\LARGE\@title\par}%
    \vskip 1.5em%
    {\large\lineskip .5em\begin{tabular}[t]{c}\@author\end{tabular}\par}%
    \vskip 1em%
    {\large\@date}%
  \end{center}%
  \par\vskip 10.08pt}
\makeatother
\begin{document}
\maketitle
\begin{abstract}
We determine the essential spectrum of the Bracken–Melloy operator and prove the existence and uniqueness, up to normalization and phase, of a maximizing eigenfunction. A localization estimate, combined with local compactness, establishes compactness of the positive part of the operator, while explicit Weyl sequences yield the essential spectrum $[-1,0]$. An explicit trial function with positive Rayleigh quotient then shows that the spectral maximum is a positive isolated eigenvalue. Every eigenfunction with nonzero eigenvalue admits a unique entire representative. Using Cauchy transforms and subharmonic estimates for an associated determinant, we prove that eigenfunctions corresponding to nonzero eigenvalues cannot vanish at the origin and that every nonzero eigenvalue is simple.
\end{abstract}

\medskip
\noindent\textit{2020 Mathematics Subject Classification.}
Primary 47A10. Secondary 47A75, 47G10, 81Q10.

\smallskip
\noindent\textit{Keywords.}
Bracken--Melloy operator, quantum backflow, essential spectrum,
spectral maximum, eigenvalue simplicity, compactness,
Cauchy transforms.

\section{Introduction and main results}
The problem of maximal probability backflow was formulated by Bracken and Melloy~\cite{BM}. The associated integral operator was subsequently studied rigorously by Penz, Grübl, Kreidl and Wagner~\cite{PGKW}, who established its boundedness, self-adjointness and noncompactness, while leaving open whether its spectral supremum is an eigenvalue. Numerical evidence for a maximizing eigenvector is also discussed in the more recent work of Fewster and Kirk-Karakaya~\cite{FKK}. Here we give analytic proofs of the essential spectrum, attainment of the spectral maximum, and simplicity of all nonzero eigenvalues.

Let $\Hspace=L^2((0,\infty),dp;\C)$, with inner product antilinear in the first argument. On $C_c^\infty(0,\infty)$ define
\begin{equation}\label{eq:kernel}
(Bf)(p)=\int_0^\infty K(p,q)f(q)\,dq,\qquad
K(p,q)=-\frac{\sin(p^2-q^2)}{\pi(p-q)}.
\end{equation}
The diagonal singularity is removable, with $K(p,p)=-2p/\pi$. We use $\sigma_{\ess}$ for the essential spectrum of a bounded self-adjoint operator: its spectrum after removal of all isolated eigenvalues of finite multiplicity.

\begin{theorem}[Essential spectrum and existence]\label{thm:existence}
The operator in \eqref{eq:kernel} has a unique bounded self-adjoint extension to $\Hspace$, satisfying $-I\le B\le I$. Moreover,
\[
\sigma_{\ess}(B)=[-1,0],\qquad B_+:=\tfrac12(|B|+B)\text{ is compact}.
\]
The number $c_{\BM}:=\sup\sigma(B)$ is an isolated positive eigenvalue of finite multiplicity.
\end{theorem}

\begin{theorem}[Analyticity and simplicity]\label{thm:simplicity}
Every eigenfunction of $B$ with nonzero eigenvalue has a unique entire representative. If $Bf=cf$ with $c\ne0$ and $f\ne0$, then
\[
f(0)\ne0,\qquad \dim_{\C}\ker(B-cI)=1.
\]
\end{theorem}

\begin{corollary}[Unique normalized maximizer]\label{cor:unique}
There is a unique $f_*\in\Hspace$ such that
\[
Bf_*=c_{\BM}f_*,\qquad \norm{f_*}_2=1,\qquad f_*(0)>0.
\]
It is real-valued on $(0,\infty)$. Every unit vector attaining the maximum of $\ip{f}{Bf}$ is of the form $e^{i\theta}f_*$ for some $\theta\in\R$.
\end{corollary}

\paragraph{Formal verification.}
All three main results have been formally verified in Lean~4.
The complete formalization is available in~\cite{LeanFormalization}.

\section{Operator representation and localization}\label{sec:representation}
\subsection{A Fourier multiplier representation}
Consider the unitary map $L:\Hspace\to L^2(\R)$ given by
\[
(Lf)(x)=e^{x/2}f(e^x).
\]
On $L^2(\R)$ we use the Fourier transform
\[
\widehat h(\xi)=(2\pi)^{-1/2}\int_{\R}e^{-i\xi x}h(x)\,dx
\]
and write $D=-i\,d/dx$ for its self-adjoint differentiation operator. The half-line Hilbert operator
\[
(H_+f)(p)=\frac1\pi\pv\int_0^\infty\frac{f(q)}{p-q}\,dq
\]
becomes, under $L$, principal-value convolution with $(2\pi\sinh(x/2))^{-1}$. Its Fourier multiplier is $-i\tanh(\pi\xi)$. To see this, the substitution $q=pt$ reduces the multiplier calculation to
\begin{equation}\label{eq:cotangent}
\frac1\pi\pv\int_0^\infty\frac{t^{a-1}}{1-t}\,dt=\cot(\pi a),\qquad a=\tfrac12+i\xi.
\end{equation}
For $0<\operatorname{Re}a<1$, splitting the integral at $1$ and substituting $t\mapsto1/t$ in the second part gives
\[
\int_0^1\frac{t^{a-1}-t^{-a}}{1-t}\,dt
=\sum_{n=0}^\infty\left(\frac1{n+a}-\frac1{n+1-a}\right)=\pi\cot(\pi a).
\]
This proves \eqref{eq:cotangent} by the partial-fraction expansion of the cotangent. In particular, the multiplier gives a bounded extension of $H_+$ to $\Hspace$.

Let $M$ denote multiplication by $e^{ip^2}$ on $\Hspace$. On the initial dense domain, direct subtraction of the two Hilbert kernels gives
\[
B=\frac i2(MH_+M^*-M^*H_+M).
\]
Let $V$ be multiplication by $e^{ie^{2x}}$ on $L^2(\R)$. Therefore
\begin{equation}\label{eq:A}
A:=LBL^*=\tfrac12\bigl\{V\tanh(\pi D)V^*-V^*\tanh(\pi D)V\bigr\}.
\end{equation}
The right-hand side is bounded and self-adjoint, with $-I\le A\le I$. It agrees with the original kernel on a dense domain, proving the extension assertion in Theorem~\ref{thm:existence}.

Set
\begin{equation}\label{eq:PQ}
a(\xi)=\frac1{1+e^{-2\pi\xi}},\quad b(\xi)=1-a(\xi),\quad P=Va(D)V^*,\quad Q=V^*b(D)V.
\end{equation}
Then
\begin{equation}\label{eq:sum}
A=P+Q-I,\qquad 0\le P,Q\le I.
\end{equation}

\subsection{The positive quadratic form at infinity}
\begin{lemma}[Tail localization]\label{lem:tail}
There are numbers $\varepsilon_M\ge0$, with $\varepsilon_M\to0$ as $M\to\infty$, such that
\[
\ip{f}{Bf}\le\varepsilon_M\norm{f}_2^2
\]
for every $f\in\Hspace$ vanishing almost everywhere on $(0,M)$.
\end{lemma}

\begin{proof}
We work in logarithmic coordinates. If $0\le\vartheta\le1$ is a real multiplication operator, define
\[
Sh=(P^{1/2}\vartheta h,\;Q^{1/2}\vartheta h).
\]
The diagonal blocks of $SS^*$ are bounded above by $I$, and its off-diagonal block is $P^{1/2}\vartheta^2Q^{1/2}$. Estimating the off-diagonal quadratic form by $2uv\le u^2+v^2$ gives
\begin{equation}\label{eq:offdiag}
\vartheta(P+Q)\vartheta\le\bigl(1+\norm{P^{1/2}\vartheta^2Q^{1/2}}\bigr)I.
\end{equation}

For $\alpha>0$, choose
\[
\vartheta(x)^2=1-e^{-\alpha e^{2x}}.
\]
By unitary multiplication on the left and right, the norm in \eqref{eq:offdiag} equals that of
\[
a(D)^{1/2}M_vb(D)^{1/2},\qquad v(x)=(1-e^{-\alpha e^{2x}})e^{-2ie^{2x}},
\]
where $M_v$ is multiplication by $v$. We claim that this norm is at most $C\alpha$, with $C$ independent of $\alpha$.

For a Schwartz function $v$, the Fourier kernel gives
\begin{equation}\label{eq:HS}
\norm{a(D)^{1/2}M_vb(D)^{1/2}}_{\mathrm{HS}}^2
=\frac1{2\pi}\int_{\R}|\widehat v(s)|^2\frac{s}{1-e^{-2\pi s}}\,ds.
\end{equation}
Indeed, after setting $s=\xi-\zeta$, the inner integral in the squared Fourier kernel is
\[
\int_{\R}a(\zeta+s)b(\zeta)\,d\zeta
=\frac r{2\pi}\int_0^\infty\frac{du}{(1+ru)(1+u)}
=\frac{s}{1-e^{-2\pi s}},\qquad r=e^{2\pi s}.
\]
The value at $s=0$ is understood by continuity and equals $1/(2\pi)$.

To apply \eqref{eq:HS}, regularize $v$ by the Schwartz functions
\[
v_\epsilon(x)=(1-e^{-\alpha e^{2x}})e^{-(\epsilon+2i)e^{2x}},\qquad \epsilon>0.
\]
Shift the Fourier contour to $\operatorname{Im}z=-\pi/4$. This yields
\[
\widehat v_\epsilon(s)=e^{-\pi s/4}\widehat w_\epsilon(s),\qquad
w_\epsilon(x)=(1-e^{i\alpha e^{2x}})e^{-(2-i\epsilon)e^{2x}}.
\]
Here the vertical sides of the contour vanish: as $\operatorname{Re}z\to-\infty$ the cutoff is $O(e^{2\operatorname{Re}z})$, while at the other endpoint
\[
\operatorname{Re}\bigl((\epsilon+2i)e^{2iy}\bigr)
=\epsilon\cos(2y)-2\sin(2y)>0\quad(-\pi/4\le y\le0).
\]
Also $|e^{-\alpha e^{2z}}|\le1$ throughout the strip. These bounds justify the contour shift for each fixed $\epsilon>0$ and real $s$.

The function
\[
s\longmapsto e^{-\pi s/2}\frac{s}{1-e^{-2\pi s}}
\]
is nonnegative, extends continuously at zero, and tends to zero at both ends of the real line. It is therefore bounded. Equation~\eqref{eq:HS} and Plancherel's identity give
\[
\norm{a(D)^{1/2}M_{v_\epsilon}b(D)^{1/2}}^2\le C_0\norm{w_\epsilon}_2^2.
\]
Since $|1-e^{i\alpha u}|\le\alpha u$, the substitution $u=e^{2x}$ shows that
\[
\norm{w_\epsilon}_2^2\le\frac{\alpha^2}{2}\int_0^\infty ue^{-4u}\,du=\frac{\alpha^2}{32}.
\]
Thus the desired norm is at most $C\alpha$, uniformly in $\epsilon$. Dominated convergence gives $M_{v_\epsilon}\to M_v$ strongly as $\epsilon\downarrow0$, so the same operator-norm bound holds for $v$.

If $h$ is supported in $[\log M,\infty)$, then $\vartheta^2\ge1-e^{-\alpha M^2}$ on its support. Apply \eqref{eq:offdiag} to $h/\vartheta$, extended by zero off this support, and use \eqref{eq:sum}. We obtain
\[
\ip{h}{Ah}\le\left(\frac{1+C\alpha}{1-e^{-\alpha M^2}}-1\right)\norm h_2^2.
\]
Taking $\alpha=M^{-1}$ makes the nonnegative factor on the right tend to zero. Conjugation by $L$ proves the lemma.
\end{proof}

\section{Essential spectrum and existence}\label{sec:spectrum}
\subsection{Local compactness and the upper inclusion}
Let $E_M$ be multiplication by $1_{(0,M)}$ on $\Hspace$, and put $F_M=I-E_M$. The operator $E_MB$ is \mbox{Hilbert--Schmidt}. Indeed, on real bounded rectangles,
\[
|K(p,q)|\le(p+q)/\pi,
\]
while for $0<p<M$ and $q>2M+1$ we have $|K(p,q)|\le2/(\pi q)$. Hence the squared kernel of $E_MB$ is integrable. It follows that
\begin{equation}\label{eq:compact}
B-F_MBF_M=E_MB+BE_M-E_MBE_M
\end{equation}
is compact.

Lemma~\ref{lem:tail} implies $F_MBF_M\le\varepsilon_M I$; the lower bound is $-I$. Compact-perturbation invariance of the essential spectrum and \eqref{eq:compact} give
\[
\sigma_{\ess}(B)\subset[-1,\varepsilon_M].
\]
Letting $M\to\infty$ yields
\begin{equation}\label{eq:upper}
\sigma_{\ess}(B)\subset[-1,0].
\end{equation}
Consequently, the image of $B$ in the Calkin algebra (the algebra of bounded operators modulo compact operators) has nonpositive spectrum. Applying continuous functional calculus to $t\mapsto\max(t,0)$ shows that the image of $B_+$ is zero. Thus $B_+$ is compact.

\subsection{Weyl sequences for the reverse inclusion}
Conjugating \eqref{eq:sum} by $V$ gives
\begin{equation}\label{eq:conjugation}
V^*AV=a(D)-I+V^{-2}b(D)V^2.
\end{equation}
Fix $\xi\in\R$ and choose $\psi\in C_c^\infty(-1,1)$ with $\norm\psi_2=1$. For $L>0$ and $r\in\R$, set
\[
h_{r,L}(x)=L^{-1/2}\psi((x-r)/L)e^{i\xi x}.
\]
These are unit vectors. Fourier scaling gives
\[
\norm{(a(D)-a(\xi))h_{r,L}}_2^2
=\int_{\R}|a(\xi+t/L)-a(\xi)|^2|\widehat\psi(t)|^2\,dt\longrightarrow0
\]
as $L\to\infty$, uniformly in $r$, by dominated convergence.

For each fixed $L$ we also have
\begin{equation}\label{eq:oscillatory}
\norm{b(D)V^2h_{r,L}}_2\longrightarrow0\qquad(r\to\infty).
\end{equation}
Here is a direct proof. Put $\lambda=e^{2r}$ and translate $x=r+y$. Apart from factors of modulus one, the Fourier transform of $V^2h_{r,L}$ at frequency $s$ is the integral of a fixed smooth amplitude supported in $[-L,L]$ against the phase
\[
\Phi_s(y)=2\lambda e^{2y}+(\xi-s)y.
\]
If $s\le2e^{-2L}\lambda$ and $\lambda$ is sufficiently large, then on this support
\[
\Phi'_s(y)=4\lambda e^{2y}+\xi-s\ge c_{L,\xi}(\lambda+|s|),\qquad
|\Phi''_s(y)|\le C_L\lambda.
\]
One integration by parts, with vanishing boundary terms, therefore gives
\[
|\widehat{V^2h_{r,L}}(s)|\le\frac{C_{L,\xi}}{\lambda+|s|}.
\]
The integral of the square of this bound over $s\le2e^{-2L}\lambda$ is $O(\lambda^{-1})$. On the complementary frequencies, $b(s)\le e^{-2\pi s}$ is uniformly exponentially small, and the unweighted Fourier mass is one by Plancherel. This proves \eqref{eq:oscillatory}.

Choose $L_n\to\infty$ and then choose $r_n$ so large that $r_n-L_n\to\infty$ and the norm in \eqref{eq:oscillatory} is at most $1/n$. By \eqref{eq:conjugation}, the unit vectors $u_n=Vh_{r_n,L_n}$ satisfy
\[
\norm{(A-(a(\xi)-1)I)u_n}_2\longrightarrow0.
\]
Their supports escape to $+\infty$, so $u_n\rightharpoonup0$. Weyl's criterion implies $a(\xi)-1\in\sigma_{\ess}(A)$. As $\xi$ ranges over $\R$, these values fill $(-1,0)$; closedness supplies the endpoints. Together with \eqref{eq:upper} and unitary equivalence, this proves $\sigma_{\ess}(B)=[-1,0]$.

\subsection{A positive quadratic form}
It remains to show that the spectral maximum is positive. Let
\[
h(t)=\sqrt{\frac37}\mkern1.35mu(3-5t)1_{(0,1)}(t),\qquad
f_\delta(p)=\delta^{-1/2}h(p/\delta),\quad\delta>0.
\]
Direct integration gives $\norm h_2=\norm{f_\delta}_2=1$. By density and the local Hilbert--Schmidt estimate, the kernel formula also applies to compactly supported $L^2$ functions. Writing $\sinc w=\sin(w)/w$, with $\sinc 0=1$, and rescaling both variables in \eqref{eq:kernel}, we find
\[
\delta^{-2}\ip{f_\delta}{Bf_\delta}=-\frac1\pi\int_0^1\int_0^1 h(s)(s+t)\sinc\!\bigl(\delta^2(s^2-t^2)\bigr)h(t)\,dt\,ds.
\]
The sinc factor tends uniformly to $1$ on this square. Hence
\[
\lim_{\delta\downarrow0}\delta^{-2}\ip{f_\delta}{Bf_\delta}
=-\frac2\pi\left(\int_0^1h(t)\,dt\right)\left(\int_0^1th(t)\,dt\right)=\frac1{14\pi}>0.
\]
Thus $\ip{f_\delta}{Bf_\delta}>0$ for all sufficiently small $\delta>0$, and $c_{\BM}>0$.

The spectrum of a bounded self-adjoint operator is compact and contains its supremum. Since the essential spectrum is nonpositive, the positive number $c_{\BM}$ is an isolated eigenvalue of finite multiplicity. This completes the proof of Theorem~\ref{thm:existence}.

\section{Analyticity and simplicity}\label{sec:simplicity}
\subsection{Entire representatives}
For fixed $q>0$, the function $z\mapsto K(z,q)$ is entire. On any compact set of $z$, it is uniformly bounded for bounded $q$ and uniformly $O(q^{-1})$ as $q\to\infty$. Consequently, for every $v\in\Hspace$ the integral
\[
\widetilde{Bv}(z):=\int_0^\infty K(z,q)v(q)\,dq
\]
converges absolutely and defines an entire function, by Cauchy--Schwarz and locally uniform domination. To identify this function with the bounded operator $Bv$ on the half-line, approximate $v$ in $L^2$ by elements of $C_c^\infty(0,\infty)$. Their integral images converge locally uniformly, while their operator images converge in $L^2$. The two limits agree almost everywhere.

If $Bf=cf$ and $c\ne0$, then $\widetilde{Bf}/c$ is therefore an entire representative of $f$. It is unique by the identity theorem. We use this representative from now on.

\subsection{Cauchy transforms and a constant jump}
Fix $c\ne0$ and a nonzero $f\in\ker(B-cI)$. On the connected slit plane $\Omega=\C\setminus[0,\infty)$ define
\begin{equation}\label{eq:cauchy}
F_1(z)=\frac1{2\pi i}\int_0^\infty\frac{e^{-iq^2}f(q)}{q-z}\,dq,\qquad
F_2(z)=\frac1{2\pi i}\int_0^\infty\frac{e^{iq^2}f(q)}{q-z}\,dq.
\end{equation}
These integrals converge absolutely and are holomorphic on $\Omega$. Set
\[
F=\begin{pmatrix}F_1\\F_2\end{pmatrix},\qquad E(z)=\diag(e^{iz^2},e^{-iz^2}),\qquad G=EF.
\]
Subtracting the two integrals and using the entire representative of $Bf$ gives
\begin{equation}\label{eq:difference}
G_1-G_2=cf\qquad\text{on }\Omega.
\end{equation}

Subscripts $+$ and $-$ denote boundary values from the upper and lower half-planes, respectively. On the open positive axis, the Cauchy jump formula yields
\begin{equation}\label{eq:jump}
G_+-G_-=\begin{pmatrix}f\\f\end{pmatrix}.
\end{equation}
For completeness, this is a local holomorphic identity. Around any fixed positive point, split each integral into a small finite interval and its complement. In the finite interval subtract the analytic density evaluated at $z$. The quotient of the difference by $q-z$ extends holomorphically across the interval. The remaining constant-density integral is a difference of logarithms, whose jump is $2\pi i$ times that density. This also supplies local holomorphic continuations of the one-sided boundary values and their derivatives.

Combining \eqref{eq:difference} and \eqref{eq:jump} gives
\[
G_+=JG_-,\qquad J=I+\frac1c\begin{pmatrix}1&-1\\1&-1\end{pmatrix},\qquad\det J=1.
\]
Since $J$ is constant, the determinant
\begin{equation}\label{eq:W}
W(z):=\det(G(z),G'(z))
\end{equation}
has identical holomorphic continuations from both sides of every positive point. Hence $W$ extends holomorphically to $\C\setminus\{0\}$.

\subsection{Removability at zero under a contradiction hypothesis}
Suppose, for a contradiction, that $f(0)=0$. We first show that $W$ is then entire.

Choose a small $b>0$ and put $d(z)=e^{-iz^2}f(z)$. Splitting the first integral in \eqref{eq:cauchy} at $b$ and subtracting $d(z)$ in the finite part gives, near zero off the slit,
\[
\int_0^b\frac{d(q)}{q-z}\,dq=d(z)\bigl\{\log(b-z)-\Log(-z)\bigr\}+\int_0^b\frac{d(q)-d(z)}{q-z}\,dq.
\]
Here $\Log(-z)$ has its cut on the positive axis. The second term, the term containing $\log(b-z)$, and the integral over $(b,\infty)$ are holomorphic near zero. Therefore
\begin{equation}\label{eq:log}
G_1(z)=-\frac{f(z)}{2\pi i}\Log(-z)+a_0(z),
\end{equation}
where $a_0$ is holomorphic near zero.

Because $f(z)=O(z)$, equation \eqref{eq:log} gives
\[
G_1(z)=O(1),\qquad G'_1(z)=O(1+|\log|z||).
\]
Using $G_2=G_1-cf$ in \eqref{eq:W}, we obtain
\[
W=c(fG'_1-f'G_1)=O(1)
\]
near zero. The singularity is removable. Under the contradiction hypothesis, $W$ is consequently entire.

\subsection{Bounded circular means}
The next step controls $W$ globally without a pointwise estimate near the real axis. Write $N=\norm f_2$. For $y=\operatorname{Im}z\ne0$, Cauchy--Schwarz in \eqref{eq:cauchy} and its derivative gives
\begin{equation}\label{eq:bounds}
|F_j(z)|\le\frac{N}{2\sqrt\pi\,|y|^{1/2}},\qquad
|F'_j(z)|\le\frac{N}{2\sqrt{2\pi}\,|y|^{3/2}},\qquad j=1,2.
\end{equation}
Indeed, the relevant half-line integrals are bounded by
\[
\int_{\R}\frac{dt}{(t-\operatorname{Re}z)^2+y^2}=\frac\pi{|y|},\qquad
\int_{\R}\frac{dt}{((t-\operatorname{Re}z)^2+y^2)^2}=\frac\pi{2|y|^3}.
\]
Let $\Sigma=\diag(1,-1)$. Since $\det E=1$ and $E^{-1}E'=2iz\Sigma$, differentiation of $G=EF$ yields
\[
W=\det\bigl(F,F'+2iz\Sigma F\bigr).
\]
Thus \eqref{eq:bounds} implies
\begin{equation}\label{eq:Wbound}
|W(z)|\le C\bigl(|y|^{-2}+|z|\,|y|^{-1}\bigr).
\end{equation}
For $R\ge1$ and $\sin\theta\ne0$, this gives
\[
|W(Re^{i\theta})|^{1/4}\le C_1|\sin\theta|^{-1/2}.
\]
The majorant is integrable over $[0,2\pi]$. Since $W$ is entire, the two real-axis points on each circle cause no difficulty, and
\begin{equation}\label{eq:means}
\sup_{R\ge1}\frac1{2\pi}\int_0^{2\pi}|W(Re^{i\theta})|^{1/4}\,d\theta<\infty.
\end{equation}

To turn this integral estimate into a pointwise bound, use the nonnegative subharmonic function $u=|W|^{1/4}$. If $|z|\le R/2$, the Poisson inequality gives
\[
u(z)\le\frac1{2\pi}\int_0^{2\pi}\frac{R^2-|z|^2}{|Re^{i\theta}-z|^2}u(Re^{i\theta})\,d\theta
\le\frac3{2\pi}\int_0^{2\pi}u(Re^{i\theta})\,d\theta.
\]
For any $z\in\C$ we may take $R\ge\max\{1,2|z|\}$. Equation~\eqref{eq:means} therefore bounds $u$ on the whole plane. Hence $W$ is bounded, and Liouville's theorem makes it constant.

We now show that this constant is zero. For $T>0$, splitting either Cauchy integral at $T$ gives
\[
\sqrt R\,|F_j(iR)|\le\frac{\norm f_{L^1(0,T)}}{2\pi\sqrt R}+\frac{\norm f_{L^2(T,\infty)}}{2\sqrt{2\pi}}.
\]
In the first term we used $|q-iR|\ge R$; in the second we used $\int_0^\infty(q^2+R^2)^{-1}\,dq=\pi/(2R)$. Letting first $R\to\infty$ and then $T\to\infty$ proves
\[
\sqrt R\,F_j(iR)\longrightarrow0,\qquad j=1,2.
\]
Together with $F'_j(iR)=O(R^{-3/2})$ from \eqref{eq:bounds}, the determinant expression preceding \eqref{eq:Wbound} gives $W(iR)\to0$. Its constant value is therefore zero.

\subsection{Completion of the simplicity and uniqueness proofs}
The function $G_1$ is not identically zero, since its jump is $f$. On a nonempty open set where $G_1\ne0$, the equality $W=0$ gives
\[
\left(\frac{G_2}{G_1}\right)'=\frac W{G_1^2}=0.
\]
Thus $G_2=\kappa G_1$ there for some $\kappa\in\C$. The identity theorem extends this relation throughout the connected domain $\Omega$. If $\kappa=1$, equation \eqref{eq:difference} forces $f=0$. If $\kappa\ne1$, the same equation gives $G_1=cf/(1-\kappa)$, so $G_1$ has an entire extension and its jump is zero. Equation~\eqref{eq:jump} again forces $f=0$. Both cases contradict the choice of $f$.

We have proved $f(0)\ne0$ for every nonzero vector in $\ker(B-cI)$, $c\ne0$. Entire representatives depend linearly on the eigenfunction, so evaluation at zero is an injective complex-linear map
\[
\ker(B-cI)\longrightarrow\C,\qquad f\longmapsto f(0).
\]
The eigenspace is therefore one-dimensional. Together with Section~4.1, this proves Theorem~\ref{thm:simplicity}.

Finally, Theorem~\ref{thm:existence} supplies an eigenvector at $c_{\BM}>0$, and Theorem~\ref{thm:simplicity} makes its eigenspace one-dimensional. Normalize it to have norm one and positive real value at zero. Since the kernel is real, its complex conjugate belongs to the same eigenspace and has the same value at zero. Injectivity of evaluation implies that the normalized eigenvector equals its conjugate.

If a unit vector $v$ attains the Rayleigh supremum, then
\[
0=\ip{v}{(c_{\BM}I-B)v}=\norm{(c_{\BM}I-B)^{1/2}v}_2^2.
\]
It follows that $Bv=c_{\BM}v$. Simplicity now gives $v=e^{i\theta}f_*$, proving Corollary~\ref{cor:unique}.

\end{document}